\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor,hyperref}

\definecolor{nav}{RGB}{19,75,91}
\hypersetup{colorlinks=true,urlcolor=nav,linkcolor=black,citecolor=nav,pdfauthor={Jiarui Zhang},pdftitle={Ordered face deficits for polytopes with intersecting facets}}
\begin{document}
\begin{center}
{\small\sffamily\color{nav} PREPRINT\qquad JANUARY 2027\par}
\vspace{10pt}
{\LARGE\bfseries\color{nav} Ordered face deficits for polytopes\\[3pt]with intersecting facets\par}
\vspace{8pt}
{\large \href{https://orcid.org/0009-0007-3220-6520}{Jiarui Zhang}\par}
\end{center}
\begin{abstract}
We bound the face numbers of a polytope by measuring affine dependencies on the facets of its polar. For each facet in a chosen order, we first factor out the relations supported on intersections with earlier facets. A common regular triangulation separates the remaining contributions in the face ring. This gives a deficit from the cyclic upper bound for each face number and a correction for dependencies on ridges. A pyramid over a cube shows why the order matters and why simply adding the costs of individual facets can fail.
\end{abstract}
\section*{1 Results}\label{results}

For a polytope \(R\), its deformation cone consists here of the convex, positively homogeneous functions that are linear on each cone of its normal fan, modulo linear functions. These are support functions of weak Minkowski summands, with translations identified. We denote the dimension of this cone by \(t(R)\). A full-dimensional polytope is \textbf{Minkowski indecomposable} if all its Minkowski summands are translates of nonnegative dilates of the polytope. Equivalently, \(t(R)=1\).

Write \(C(n,D)\) for the cyclic \(D\)-polytope with \(n\) vertices. With polarity taken about an interior point, put

\[
U_{D,s}(n)=f_s(C(n,D)^\circ),\qquad U_D(n)=U_{D,0}(n).
\]

Thus \(U_{2p}(n)=\binom{n-p}{p}+\binom{n-p-1}{p-1}\) and \(U_{2p+1}(n)=2\binom{n-p-1}{p}\). Throughout, a binomial coefficient with nonnegative upper index and larger lower index is zero.

Fix \(D\ge3\), \(p=\lfloor D/2\rfloor\) and a full-dimensional
\(D\)-polytope \(R\) with \(n\) facets. Write \(r=n-D-t(R)\).

\textbf{Theorem 1.} For \(0\le s<D\),
\[
 f_s(R)\le U_{D,s}(n)-c_s r,\qquad
 c_0=p,\quad c_s=\binom{p+1}{s+1}\quad(s\ge1). \tag{1}
\]
For \(t(R)=1\) the vertex bound becomes
\[
 f_0(R)\le U_D(n)-p(n-D-1). \tag{2}
\]
Our main estimate is Theorem 2. It records the order of the polar
facets and distinguishes dependencies inherited from their intersections
from the remaining dependencies. In dimension six, for example, (2)
gives \(156-3\cdot6=138\) at \(n=13\).

\subsection*{1.1 Relation to earlier bounds}\label{relation-to-earlier-bounds}

McMullen\textquotesingle s upper bound theorem {[}1{]} gives \(U_{D,s}(n)\) without a constraint on \(t\). Smilansky {[}2, Conjecture 6.12{]} proposed the bound \(1+U_{D-1}(n-1)\) for indecomposable polytopes. It holds in dimension three. More generally the full three-dimensional inequality \(f_0(R)\le n+t-1\) is known. Curtis, O\textquotesingle Brien, Padrol and Poullot {[}9, proof of Lemma 3.5{]} give it using Smilansky\textquotesingle s dimension estimate and Euler\textquotesingle s formula. Padrol and Poullot {[}3, \S{}3.3.2{]} gave counterexamples in dimension four. Pineda-Villavicencio {[}4, Theorem 1{]} determined the least possible number of vertices of a counterexample in every dimension \(D\ge4\) and the exact maximum at \(n=D+3\) in dimensions \(D\ge4\). In that range (2) gives

\[
U_D(D+3)-2p=1+U_{D-1}(D+2)+\binom{p}{2},
\]

in agreement with {[}4{]}. This special case is not a novelty claim.
We focus on the bound for a specified polytope, without claiming a
realization for every parameter tuple in this note.

For one exceptional facet on the polar side, Nevo, Pineda-Villavicencio, Ugon and Yost {[}5, Theorem 4.6{]} proved a sharp upper bound in terms of its size. Our local estimate recovers that bound. The loss of at least \(p\) facets for a nonsimplicial polytope also appears in {[}8{]}. The issue for several facets is that an affine dependence on their intersection may be counted more than once. We assign a contribution to each facet after factoring out the dependencies on its intersections with earlier facets.

\subsection*{1.2 Affine dependencies on the polar}\label{affine-dependencies-on-the-polar}

Translate \(R\) so that \(0\) is interior and write \(P=R^\circ\) with vertices \(v_1,\ldots,v_n\). For each face \(F\) let \(V(F)\) denote its vertex indices and put

\[
Z_F=\left\{z\in\mathbb R^n:
\operatorname{supp}z\subset V(F),\quad
\sum_i z_i=0,\quad\sum_i z_i v_i=0\right\}.
\]

Let \(\mathcal L(P)\) consist of vertex assignments which restrict to affine functions on all facets. Write

\[
r(P)=\dim\sum_{\dim F=D-1}Z_F,\qquad
q(P)=\dim\sum_{\dim F=D-2}Z_F .
\]

Then \(\dim\mathcal L(P)=n-r(P)\). Each affine function on a facet extends uniquely to a linear function on the ambient space because the facet hyperplane misses the origin. These extensions glue on the radial cones, giving exactly the continuous functions linear on the cones of the normal fan of \(R\). The support function \(h_R\) takes value one at all \(v_i\). For every such piecewise linear function \(g\), the functions \(h_R\pm\epsilon g\) are convex for all sufficiently small \(\epsilon>0\). Indeed, on each maximal cone the corresponding linear piece of \(h_R\) lies strictly below \(h_R\) on every fan ray outside the cone, and all these finitely many inequalities persist.

It follows that the convex functions span this space. Each such convex function is a summand of a sufficiently large multiple of \(h_R\) by the same strict inequalities. Conversely, if support functions sum to \(h_R\), each is linear wherever \(h_R\) is linear, by convexity. Quotienting out the \(D\) translations proves

\[
t(R)=n-D-r(P).
\tag{3}
\]

This proves the assertion about indecomposability and explains the parameter \(r\) in (1). We work on the polar side from now on.

\section*{2 A comparison of face rings}\label{a-comparison-of-face-rings}

Order the facets of \(P\) arbitrarily as \(F_1,\ldots,F_N\). Use \(Z_\varnothing=0\) and define

\[
\begin{aligned}
Z_i&=Z_{F_i}, &a_i&=\dim Z_i=|V(F_i)|-D,\\
W_i&=\sum_{\ell<i} Z_{F_i\cap F_\ell}, &b_i&=\dim W_i,\qquad d_i=a_i-b_i .
\end{aligned}
\]

The rank gained in adding \(Z_i\) to \(\sum_{\ell<i}Z_\ell\) is at most \(d_i\). Each ridge contributes its dependencies to \(W_i\) for the later of its two facets. Consequently

\[
\sum_i d_i\ge r(P),\qquad \sum_i b_i\ge q(P).
\tag{4}
\]

\textbf{Theorem 2 (ordered loss).} For every ordering of the facets and \(0\le s\le D-1\),

\[
U_{D,s}(n)-f_s(R)\ge
\sum_i\left[\binom{1}{s}b_i+
   \sum_{j=1}^p\binom{j}{s}\binom{d_i+j-1}{j}\right].
\tag{5}
\]

In particular, the vertex deficit is at least \(\sum_i[b_i+\binom{d_i+p}{p}-1]\). If all ridges are simplices, one has \(d_i=a_i\) and \(b_i=0\). One exceptional facet of size \(D+a\) then costs at least \(\binom{a+p}{p}-1\) vertices on the dual side, as in {[}5{]}. The significance of (5) is that it can also be used in the presence of arbitrary intersections.

\subsection*{2.1 Common parameters}\label{common-parameters}

Choose a generic vector of real heights \(w\) on the vertices of \(P\). The lower convex hulls over the facets give compatible regular triangulations \(T_i\) without new vertices and together triangulate \(\partial P\). Write \(T\) for their union. The restriction of \(T\) to the vertices of \(F_i\) is \(T_i\), since each simplex with all vertices in a face lies in that face.

For a \((D-1)\)-dimensional simplicial complex \(\Gamma\) we use

\[
\sum_{j=0}^D h_j(\Gamma)t^j=
\sum_{\sigma\in\Gamma}t^{|\sigma|}(1-t)^{D-|\sigma|},
\]

including the empty face. Let \(I_\Gamma\) be its Stanley--Reisner ideal, generated by the squarefree monomials of nonfaces. For a real vector space \(E\), write \(\mathcal P_j(E)\) for its homogeneous polynomials of degree \(j\). For any ideal \(I\) in the ambient polynomial ring, \((I|_E)_j\) denotes the restrictions of its degree \(j\) part to \(E\).

We use the standard face ring formula for a triangulated ball or sphere. If a matrix \(A\) with \(D\) rows is nonsingular on the columns of every maximal simplex, then

\[
h_j(\Gamma)=\dim\mathcal P_j(\ker A)-\dim(I_\Gamma|_{\ker A})_j .
\tag{6}
\]

Indeed, balls and spheres are Cohen--Macaulay over \(\mathbb R\). The linear forms specified by the rows give a system of parameters by the column condition. The Artinian reduction has Hilbert series \(h(\Gamma,t)\), and quotienting by the row forms first restricts polynomials to \(\ker A\). See {[}6, \S{}2{]} and {[}7{]}.

Take \(A=[v_1,\ldots,v_n]\) and \(L=\ker A\). The vertices of a maximal simplex in a facet are linearly independent since they are affinely independent in a hyperplane missing zero. Thus \(A\) and its column restrictions \(A_i\) to \(V(F_i)\) are admissible parameters. The kernel of \(A_i\), extended by zero, is precisely \(Z_i\). This follows by applying a linear form that takes value one on \(F_i\). In particular, \(Z_i\subseteq L\). For \(1\le j\le p\) put

\[
\delta_j=\binom{n-D+j-1}{j}-h_j(T)=\dim(I_T|_L)_j .
\]

\subsection*{2.2 Separating contributions from intersecting facets}\label{separating-contributions-from-intersecting-facets}

\textbf{Lemma 3.} For each \(i\) there is \(J_i\subseteq V(F_i)\) missing at most \(b_i\) vertices such that \(J_i\cap V(F_\ell)\) is a simplex of \(T\) for every \(\ell<i\).

\emph{Proof.} On the coordinates of \(V(F_i)\) choose a generic vector \(a\) with strictly positive entries. Minimize \(w\cdot u\) on

\[
(a+W_i)\cap\mathbb R_{\ge0}^{V(F_i)} .
\]

This set is compact since the sum of the entries is fixed. No vector in the affine space has more than \(b_i\) zero entries. Indeed, on any \(b_i+1\) coordinates the projection of \(W_i\) is a proper subspace and the projection of \(a\) can avoid all such subspaces simultaneously.

Let \(J_i\) be the positive support of a minimizer. Suppose \(S=J_i\cap V(F_\ell)\) is a nonface for some \(\ell<i\). Let \(z\) assign equal masses of total one to \(S\). Express its barycenter in the smallest simplex of the triangulated intersection containing that barycenter, obtaining weights \(\tilde z\). Then

\[
z-\tilde z\in Z_{F_i\cap F_\ell}\subseteq W_i,\qquad
w\cdot(z-\tilde z)>0 .
\]

Equality in the height comparison would put all of \(S\) in a single lower simplex, by a supporting affine function at the barycenter. Subtracting a sufficiently small positive multiple of \(z-\tilde z\) from the minimizer is feasible, since off \(S\) it only adds mass. This contradicts minimality. \(\square\)

Put \(E_i=\{z\in Z_i:\operatorname{supp}z\subseteq J_i\}\). Then \(\dim E_i\ge d_i\). For \(j\ge1\) let \(B_{ij}=(I_{T_i}|_{E_i})_j\). Restriction of homogeneous polynomials from \(Z_i\) to \(E_i\) is surjective and carries the image of the nonface ideal onto its image on \(E_i\). The induced map of quotients is therefore surjective, so (6) gives

\[
\dim B_{ij}\ge\binom{d_i+j-1}{j}-h_j(T_i).
\]

Choose a monomial basis of restrictions for \(B_{ij}\), meaning a basis consisting of restrictions of monomials from the ideal. All representatives can be taken to have support in \(J_i\). Each such monomial belongs to \(I_T\) and vanishes on the whole of \(Z_\ell\) for \(\ell<i\). Otherwise its support would be contained in \(J_i\cap V(F_\ell)\), a simplex by Lemma 3.

For fixed \(j\) the representatives from all facets are therefore independent upon restriction to \(L\). In a linear relation restrict first to \(E_1\), then to \(E_2\), and continue in order. This proves

\[
\delta_j+\sum_i h_j(T_i)\ge
\sum_i\binom{d_i+j-1}{j}\qquad(1\le j\le p).
\tag{7}
\]

At \(j=1\) the left hand side equals \(\sum_i a_i\), so one can add \(\sum_i b_i\) to the right hand side. This extra term records the dependencies on the intersections.

\subsection*{2.3 Counting the faces}\label{counting-the-faces}

For a triangulated \((D-1)\)-ball \(B\) one has \(h_j(B,\partial B)=h_{D-j}(B)\), with the relative polynomial defined by summing only over interior simplices. For a sphere the ordinary vector is symmetric. To see both identities, expand

\[
t^D h(B,1/t)=\sum_{\sigma\in B}(t-1)^{D-|\sigma|}
\]

by multiplying each term by \((t+(1-t))^{|\sigma|}\). For a fixed \(\tau\subseteq\sigma\) the coefficient after grouping is \(\sum_{\sigma\supseteq\tau}(-1)^{D-|\sigma|}\), equal to one for an interior face and zero for a boundary face by the Euler characteristic of its link. The sphere calculation gives one for every face.

The cyclic sphere has \(h_j=\binom{n-D+j-1}{j}\) for \(j\le p\), by neighborliness. The face transform gives \(f_{D-1-s}=\sum_j\binom{D-j}{s}h_j\). Hence

\[
U_{D,s}(n)-f_{D-1-s}(T)
=\sum_{j=1}^p\left[\binom{D-j}{s}
+\mathbf{1}_{\{2j<D\}}\binom{j}{s}\right]\delta_j .
\tag{8}
\]

For \(s\ge1\), the number of \((D-1-s)\)-simplices in \(T_i\) with relative interior in \(\operatorname{relint}F_i\) is \(\sum_j\binom{j}{s}h_j(T_i)\) by the relative symmetry just proved. These are additional to the at least one simplex contributed by each old face of the dimension in question. For \(s=0\), a facet contributes \(\sum_j h_j(T_i)-1\) additional maximal simplices. In both cases,

\[
f_{D-1-s}(T)-f_s(R)\ge\sum_i\sum_{j=1}^D\binom{j}{s}h_j(T_i).
\]

The coefficient of \(\delta_j\) in (8) is at least \(\binom{j}{s}\). By nonnegativity in (6), the last two displays and (7), with its gain at \(j=1\), prove (5). Since \(\binom{d_i+j-1}{j}\ge d_i\) for \(j\ge1\), (4) gives

\[
U_{D,s}(n)-f_s(R)\ge c_s r(P)+\mathbf{1}_{\{s\le1\}} q(P).
\tag{9}
\]

This proves the upper bounds in Theorem 1.

\section*{3 An example where the order matters}
Let \(P\) be the pyramid over the three-dimensional cube. It has nine
vertices, one cubic facet and six square pyramids as side facets. The
cube has four affine dependencies. Each side has one, supported on its
square base. These six square relations span the four-dimensional
space on the cube. Indeed a height function satisfying all six square
relations is determined by its values at one vertex and its three
neighbors, by extending across squares. Thus \(r(P)=q(P)=4\).

If the cube comes first, its pair \((b_i,d_i)\) is \((0,4)\), and
each side contributes \((1,0)\). The resulting vertex deficit bound
is \(14+6=20\), equal to the actual deficit \(27-7\).
If the six sides come first, they give \((0,1)\) each and the
cube gives \((4,0)\), hence a bound of \(12+4=16\). Both statements
are about the dual \(R\). Adding the seven exceptional-facet costs
as if their relations were independent would give \(14+12=26\),
which is false. This also shows why the simplicial-ridge
specialization cannot be used here.

\section*{Verification and provenance}
\begingroup\small
The file \texttt{OrderLoss.lean} checks the linear separation argument and the addition of the degree bounds given their respective hypotheses. \texttt{CyclicCounts.lean} checks specializations of the numerical upper bound, not its attainability. For the pyramid in Section 3, \texttt{verify.py} computes every intersection space by rational elimination. All 5,040 orders satisfy (5). The vertex bounds on the deficit are 14, 15, 16, 17 and 20, with 720 orders attaining 20. The triangulation and Hilbert series arguments are not formalized.

This article revises part of an \href{https://github.com/jiaruiz077-cloud/F06-math-/blob/a6778b69da1f477ab410123d702851d3b148f510/10-Upper-Bounds-for-Polytopes-of-Prescribed-Deformation-Dimension.pdf}{earlier public preprint}. Generative AI contributed substantially to the mathematical arguments and writing. OpenAI Codex assisted with literature comparisons, revision, Lean proofs and finite checks. Selected counting identities were adapted from a Gemini-assisted Lean development. No external peer review is claimed.\par\endgroup
\section*{References}
\begingroup\small
{[}1{]} P. McMullen. \href{https://doi.org/10.1112/S0025579300002850}{The maximum numbers of faces of a convex polytope}. \emph{Mathematika} \textbf{17} (1970), 179--184.

{[}2{]} Z. Smilansky. Decomposability of polytopes and polyhedra. \emph{Geometriae Dedicata} \textbf{24} (1987), 29--49. Conjecture 6.12, also stated in {[}3{]} and {[}4{]}.

{[}3{]} A. Padrol and G. Poullot. \href{https://arxiv.org/abs/2512.05307}{The graph of implicit edge dependencies for indecomposability and beyond}. Preprint, especially \S{}3.3.2.

{[}4{]} G. Pineda-Villavicencio. \href{https://arxiv.org/html/2612.35863v1}{Sharp vertex counts for counterexamples to Smilansky\textquotesingle s vertex--facet conjecture}. Preprint, 21 December 2026, Theorem 1.

{[}5{]} E. Nevo, G. Pineda-Villavicencio, J. Ugon and D. Yost. \href{https://arxiv.org/pdf/1510.08258\#page=15}{Almost simplicial polytopes I. The lower and upper bound theorems}. Corollary 4.5 and Theorem 4.6 in the preprint.

{[}6{]} M. Larson, S. Payne and A. Stapledon. \href{https://doi.org/10.5802/alco.293}{Resolutions of local face modules, functoriality, and vanishing of local h-vectors}. \emph{Algebraic Combinatorics} \textbf{6} (2023), 1057--1072. See the \href{https://sites.lsa.umich.edu/sdpayne/wp-content/uploads/sites/1450/2025/08/LocalFaceModules-compressed.pdf\#page=7}{parameter criterion and Hilbert series formula}.

{[}7{]} G. Reisner. Cohen--Macaulay quotients of polynomial rings. \emph{Advances in Mathematics} \textbf{21} (1976), 30--49.

{[}8{]} H. Sjöberg and G. M. Ziegler. \href{https://arxiv.org/pdf/1803.04801\#page=16}{Characterizing face and flag vector pairs for polytopes}. See the exclusion of face numbers close to the cyclic bound.

{[}9{]} J. Curtis, G. O\textquotesingle Brien, A. Padrol and G. Poullot. \href{https://arxiv.org/pdf/2610.13441\#page=9}{Deformation cones of 2-cubical combinatorial zonotopes}. See the proof of Lemma 3.5 for the three-dimensional dimension estimate.
\endgroup

\end{document}